\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1.25in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={The minimum number of generators of a positive cone in Fn x Z},
  pdfauthor={Hang Lu Su},
  pdfkeywords={left-orderable group, positive cone, isolated left-order, free group,
    finite-index subgroup}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\inv}{^{-1}}
\newcommand{\ab}{\mathrm{ab}}
\begin{document}

\title[The number of generators of a positive cone in $F_n\times\Z$]
      {The minimum number of generators of a positive cone in $F_n\times\Z$}

\author{Hang Lu Su}


\begin{abstract}
For every even $n\ge2$, the paper ``Finitely generated positive cones in
$F_n\times\Z$'' (arXiv:2608.31103) constructs a positive cone on
$F_n\times\Z$ which is finitely generated as a semigroup; its proof
yields a generating set of $6n-5$ elements. We show that $n+2$ of these
elements suffice, and that no positive cone on $F_n\times\Z$ is generated
by fewer than $n+2$ elements. Thus $n+2$ is the minimum number of
semigroup generators of a positive cone on $F_n\times\Z$.
\end{abstract}

\maketitle

\section{Introduction}

In \cite[Theorem~1.1]{Su26}, a positive cone which is finitely generated
as a semigroup was constructed on $F_n\times\Z$ for every even $n\ge2$.
This addendum determines the least number of semigroup generators of
such a cone. We use the notation and terminology of \cite{Su26}
throughout. In particular, a positive cone of a group $G$ is a
subsemigroup $P\subseteq G$ with $G=P\sqcup P\inv\sqcup\{1\}$, and
$\langle S\rangle^+$ denotes the semigroup of non-empty products of
elements of $S$.

\begin{theorem}\label{thm:main}
Let $n\ge2$ be an even integer.
\begin{enumerate}
\item The positive cone $K\cap P_H$ of $K\cong F_n\times\Z$ constructed
in \cite[proof of Theorem~1.1]{Su26} is generated as a semigroup by the
set $M$ of $n+2$ elements displayed in \eqref{eq:M}.
\item If $S\subseteq F_n\times\Z$ and $\langle S\rangle^+$ is a positive
cone of $F_n\times\Z$, then $|S|\ge n+2$.
\end{enumerate}
Consequently, the minimum number of semigroup generators of a positive
cone of $F_n\times\Z$ is $n+2$, and it is attained by $K\cap P_H$.
\end{theorem}

In the terminology of Ito~\cite{Ito}, the isolated left-order with
positive cone $K\cap P_H$ has rank $n+2$, and every isolated left-order
of $F_n\times\Z$ has rank at least $n+2$. Combined with
\cite[Corollary~1.2]{Su26}, the theorem shows that for $n\ge2$ the group
$F_n\times\Z$ has a finitely generated positive cone exactly when $n$ is
even, and that the least number of generators is then $n+2$.

The elements of $M$ are $b^{6(n-1)}$ and $n+1$ elements of the form
$b^pab^q$. They belong to the generating set $S_K$ produced by the proof
in \cite{Su26}, which has $6n-5$ elements (Remark~\ref{rmk:size}); the
bound $7(n-1)$ is recorded in \cite[Chapter~12]{SuThesis}. For $n=2$,
part~(1) says that four of the seven generators displayed in
\cite[proof of Corollary~1.3]{Su20} suffice (Remark~\ref{rmk:base}).

Part~(2) is a case of an elementary general bound: if the abelianisation
of a group $G$ has torsion-free rank $r\ge2$, then no positive cone of
$G$ is generated by $r$ or fewer elements (Lemma~\ref{lem:general}). For
$G=F_n\times\Z$, the fact that a generating set of a positive cone
generates $G$ as a group gives only $|S|\ge n+1$, the least number of
generators of $G$; this is the bound used in \cite[Section~5]{Su20}.
Lemma~\ref{lem:general} improves it by one.

Section~\ref{sec:setup} recalls the construction and makes its
generators explicit. Section~\ref{sec:upper} proves part~(1) and
Section~\ref{sec:lower} proves part~(2). Section~\ref{sec:remarks}
contains examples and shows that $K\cap P_H$ maps onto the abelianisation
of $K$.

\section{The cone and its Schreier generators}\label{sec:setup}

Recall from \cite[Section~3]{Su26} the group
$\Gamma_2=\langle a,b\mid ba^2b=a\rangle$, its positive cone
$P_2=\langle a,b\rangle^+$ \cite[Theorem~5]{DD}, the epimorphism
$\varphi\colon\Gamma_2\to\Z/6\Z$ with $\varphi(a)=4$ and
$\varphi(b)=1$, its kernel $H$, and the isomorphism
\[
  \psi\colon H\longrightarrow F_2\times\Z
    =\langle x,y,z\mid[x,z],[y,z]\rangle,
  \qquad
  \psi(ab^2)=x,\quad\psi(a^2b^2a^2)=y,\quad\psi(a^3)=z.
\]
The element $a^3$ is central in $\Gamma_2$. By
\cite[Proposition~3.3]{Su26}, the set
\[
  Y=\{ab^2,\ b\inv ab^3,\ b^{-2}ab^4,\ b^{-3}ab^5,
        \ b^{-4}a,\ b^{-5}ab,\ b^6\}
\]
generates the positive cone $P_H=H\cap P_2=\langle Y\rangle^+$ of $H$.
We name the elements of $Y$ other than $b^6$:
\[
  w_s:=b^{-s}ab^{r_s}\quad(0\le s\le5),
  \qquad(r_0,r_1,r_2,r_3,r_4,r_5):=(2,3,4,5,0,1).
\]

\begin{lemma}\label{lem:six}
In $\Gamma_2$,
\begin{equation}\label{eq:six}
\begin{aligned}
w_0&=b^6w_5w_1, & w_1&=w_0w_2, & w_2&=w_1w_3,\\
w_3&=w_2w_4b^6, & w_4&=w_3w_5, & w_5&=w_4w_0.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $s\in\Z$ put $\tilde w_s:=b^{-s}ab^{s+2}$. The defining relation
gives $b\inv a=a^2b$, and therefore
\[
  \tilde w_s=b^{-(s-1)}\,(b\inv a)\,b^{s+2}=b^{-(s-1)}a\cdot ab^{s+3}
   =\tilde w_{s-1}\tilde w_{s+1}.
\]
Now $\tilde w_s=w_s$ for $0\le s\le3$, while $\tilde w_4=w_4b^6$,
$\tilde w_5=w_5b^6$, $\tilde w_{-1}=bab=b^6w_5$ and
$\tilde w_6=b^{-6}w_0b^6$. Substituting these into
$\tilde w_s=\tilde w_{s-1}\tilde w_{s+1}$ for $s=0,\dots,5$ gives
\eqref{eq:six}, after cancelling $b^6$ on the right when $s=4$ or $s=5$.
\end{proof}

\begin{lemma}\label{lem:coordinates}
We have $w_0w_2w_4=a^3$ and
\begin{equation}\label{eq:coordinates}
\begin{aligned}
\psi(w_0)&=x, & \psi(w_1)&=yxz\inv, & \psi(w_2)&=x\inv yxz\inv,\\
\psi(w_3)&=x\inv y\inv x\inv yx, & \psi(w_4)&=x\inv y\inv z^2,
 & \psi(w_5)&=x\inv y\inv xz^2,\\
\psi(b^6)&=y\inv x\inv yxz\inv .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The first equality in \eqref{eq:coordinates} is the definition of
$\psi$. Since $a^3$ is central and $b\inv a=a^2b$, we have
$(a^2b^2a^2)(ab^2)=a^3\cdot a^2b^4=a^3\cdot b\inv ab^3=a^3w_1$, so
$yx=z\,\psi(w_1)$. By \eqref{eq:six}, $w_2=w_0\inv w_1$ and
$w_3=w_1\inv w_2$. Next,
$w_0w_2w_4=ab^2\cdot b^{-2}ab^4\cdot b^{-4}a=a^3$, so
$w_4=w_2\inv w_0\inv a^3$. Finally $w_5=w_3\inv w_4$ and
$b^6=w_4\inv w_2\inv w_3$, again by \eqref{eq:six}. Applying $\psi$ and
cancelling freely gives the stated words.
\end{proof}

The formula for $\psi(b^6)$ is also in \cite[Section~4]{Su26}, and the
seven words in \eqref{eq:coordinates} are those displayed in
\cite[proof of Corollary~1.3]{Su20}.

\subsection*{The subgroup \texorpdfstring{$K$}{K} and positions}
Fix an even integer $n\ge2$ and put $N:=(n-2)/2$, so that $n-1=2N+1$.
Recall from \cite[Section~4]{Su26} the set
$V_n=\{v_0,v_1,\dots,v_{n-2}\}$, the permutations $\sigma_x$ and
$\sigma_y$ of $V_n$, which satisfy $\sigma_x^2=\sigma_y^2=1$ and
$\sigma_x(v_0)=v_0$, the right action of $F_2=\langle x,y\rangle$ on
$V_n$ given by $v\cdot x=\sigma_x(v)$ and $v\cdot y=\sigma_y(v)$, the
stabiliser $K_n$ of $v_0$, the element $g=y\inv x\inv yx$, and the
permutation $\theta(v)=v\cdot(yx)=\sigma_x(\sigma_y(v))$. By
\cite[Proposition~4.1]{Su26}, $\theta$ is an $(n-1)$-cycle,
$v\cdot g=\theta^2(v)$ for every $v\in V_n$, and $K_n$ is free of rank
$n$ and has index $n-1$ in $F_2$.

Recall from \cite[Section~5]{Su26} the projection
$\rho\colon F_2\times\Z\to F_2$, the subgroup
$K=\psi\inv(\rho\inv(K_n))$ of $H$, which is isomorphic to
$F_n\times\Z$ and has index $n-1$ in $H$, and the right transversal
\[
  T=\{b^{6k}\mid0\le k\le n-2\}
\]
for $K$ in $H$. The group $H$ acts on $V_n$ through $\rho\circ\psi$; for
$q\in H$ we write $v\cdot q:=v\cdot\rho(\psi(q))$. This action is
transitive and $K$ is the stabiliser of $v_0$. The positive cone of
\cite[Theorem~1.1]{Su26} is $K\cap P_H$.

Since $\theta$ is an $(n-1)$-cycle, $i\mapsto\theta^i(v_0)$ is a
bijection from $\Z/(n-1)\Z$ to $V_n$. We call $i$ the \emph{position} of
$\theta^i(v_0)$, and for $q\in H$ we write $i\cdot q$ for the position of
$\theta^i(v_0)\cdot q$. The position of $v_i$ is in general not $i$: by
the proof of \cite[Proposition~4.1(2)]{Su26}, $v_{2j}$ has position $j$
for $0\le j\le N$, and $v_{2j-1}$ has position $-j$ for $1\le j\le N$.

\begin{lemma}\label{lem:positions}
For every $i\in\Z/(n-1)\Z$,
\begin{equation}\label{eq:reflections}
  \sigma_x(\theta^i(v_0))=\theta^{-i}(v_0),
  \qquad
  \sigma_y(\theta^i(v_0))=\theta^{-i-1}(v_0).
\end{equation}
Consequently $i\cdot b^6=i+2$ and
\begin{equation}\label{eq:action}
  i\cdot w_0=-i,\quad i\cdot w_1=i+1,\quad i\cdot w_2=1-i,\quad
  i\cdot w_3=2-i,\quad i\cdot w_4=i-1,\quad i\cdot w_5=1-i.
\end{equation}
\end{lemma}

\begin{proof}
As $\theta=\sigma_x\sigma_y$ and $\sigma_x^2=\sigma_y^2=1$, we have
$\sigma_x\theta\sigma_x=\sigma_y\sigma_x=\theta\inv$ and
$\sigma_y=\sigma_x\theta$. Since $\sigma_x$ fixes $v_0$, this gives
$\sigma_x(\theta^i(v_0))=\theta^{-i}(\sigma_x(v_0))=\theta^{-i}(v_0)$
and $\sigma_y(\theta^i(v_0))=\sigma_x(\theta^{i+1}(v_0))
=\theta^{-i-1}(v_0)$. Thus on positions $x$ and $x\inv$ act by
$i\mapsto-i$, and $y$ and $y\inv$ act by $i\mapsto-i-1$. The remaining
assertions follow by reading the words in \eqref{eq:coordinates} from
left to right and applying $\rho$; for $b^6$, see also
\cite[Proposition~4.1(1)]{Su26}.
\end{proof}

\subsection*{Schreier generators}
For $i\in\Z/(n-1)\Z$, let $\kappa(i)\in\{0,\dots,n-2\}$ be determined by
$2\kappa(i)\equiv i\pmod{n-1}$, and put
\[
  t_i:=b^{6\kappa(i)}\in T.
\]
Since $2(N+1)=n\equiv1\pmod{n-1}$, the integer $\kappa(i)$ is the least
non-negative residue of $(N+1)i$ modulo $n-1$. By
Lemma~\ref{lem:positions}, $0\cdot t_i=2\kappa(i)=i$. Hence $t_i$ is the
element of $T$ representing the coset of $K$ at position $i$; that is,
$\overline q=t_{0\cdot q}$ for every $q\in H$. Recall from
\cite[Section~2]{Su26} the elements
$\gamma(t,q)=tq\,\overline{tq}\inv\in K$, for $t\in T$ and $q\in H$. Thus
$\gamma(t_i,q)=t_i\,q\,t_{i\cdot q}\inv$, and
\begin{equation}\label{eq:cocycle}
  \gamma(t,qq')=\gamma(t,q)\,\gamma(\overline{tq},q'),
  \qquad\text{that is,}\qquad
  \gamma(t_i,qq')=\gamma(t_i,q)\,\gamma(t_{i\cdot q},q'),
\end{equation}
for $q,q'\in H$. For the elements of $Y$ we obtain, as in
\cite[proof of Theorem~1.1]{Su26},
\begin{equation}\label{eq:sandwich}
  \gamma(t_i,w_s)=b^{\,6\kappa(i)-s}\,a\,b^{\,r_s-6\kappa(i\cdot w_s)}
  \qquad(0\le s\le5)
\end{equation}
and, since $\kappa(i+2)=\kappa(i)+1$ unless $\kappa(i)=n-2$, which
happens exactly when $i=-2$,
\begin{equation}\label{eq:delta}
  \gamma(t_i,b^6)=
  \begin{cases}b^{6(n-1)}&\text{if } i=-2,\\ 1&\text{otherwise.}\end{cases}
\end{equation}
Every $\gamma(t_i,w_s)$ lies in $K$ and, by \cite[Lemma~3.2]{Su26}, in
$P_2$. Hence $\gamma(t_i,w_s)\in K\cap P_H$, and in particular
$\gamma(t_i,w_s)\ne1$; likewise $b^{6(n-1)}\in K\cap P_H$. By
\cite[Lemma~2.2 and proof of Theorem~1.1]{Su26},
\begin{equation}\label{eq:SK}
  K\cap P_H=\langle S_K\rangle^+,
  \qquad
  S_K=\{\gamma(t_i,w_s):i\in\Z/(n-1)\Z,\ 0\le s\le5\}
      \cup\{b^{6(n-1)}\}.
\end{equation}

\subsection*{The generating set}
Define
\begin{equation}\label{eq:M}
  M:=\{b^{6(n-1)},\ \gamma(t_0,w_2),\ \gamma(t_N,w_0),\
        \gamma(t_{-N},w_4)\}
     \cup\{\gamma(t_{-j},w_1),\ \gamma(t_j,w_4):1\le j\le N\}.
\end{equation}
By \eqref{eq:sandwich} and \eqref{eq:action}, the elements of $M$ other
than $b^{6(n-1)}$ are
\begin{equation}\label{eq:M-explicit}
\begin{aligned}
\gamma(t_0,w_2)&=b^{-2}ab^{\,4-6\kappa(1)}, &
\gamma(t_{-j},w_1)&=b^{\,6\kappa(-j)-1}ab^{\,3-6\kappa(1-j)},\\
\gamma(t_N,w_0)&=b^{\,6\kappa(N)}ab^{\,2-6\kappa(-N)}, &
\gamma(t_j,w_4)&=b^{\,6\kappa(j)-4}ab^{-6\kappa(j-1)},\\
\gamma(t_{-N},w_4)&=b^{\,6\kappa(-N)-4}ab^{-6\kappa(N)}.
\end{aligned}
\end{equation}

\section{Generation by \texorpdfstring{$M$}{M}}\label{sec:upper}

\begin{lemma}\label{lem:lifted}
For every $i\in\Z/(n-1)\Z$,
\begin{align}
\gamma(t_i,w_0)&=\gamma(t_i,b^6)\,\gamma(t_{i+2},w_5)\,\gamma(t_{-i-1},w_1),
 \tag{R0}\label{R0}\\
\gamma(t_i,w_1)&=\gamma(t_i,w_0)\,\gamma(t_{-i},w_2), \tag{R1}\label{R1}\\
\gamma(t_i,w_2)&=\gamma(t_i,w_1)\,\gamma(t_{i+1},w_3), \tag{R2}\label{R2}\\
\gamma(t_i,w_3)&=\gamma(t_i,w_2)\,\gamma(t_{1-i},w_4)\,\gamma(t_{-i},b^6),
 \tag{R3}\label{R3}\\
\gamma(t_i,w_4)&=\gamma(t_i,w_3)\,\gamma(t_{2-i},w_5), \tag{R4}\label{R4}\\
\gamma(t_i,w_5)&=\gamma(t_i,w_4)\,\gamma(t_{i-1},w_0). \tag{R5}\label{R5}
\end{align}
\end{lemma}

\begin{proof}
Apply $\gamma(t_i,\cdot)$ to the six identities \eqref{eq:six} and
expand with \eqref{eq:cocycle}, using Lemma~\ref{lem:positions} to
follow the positions. For instance, $w_0=b^6w_5w_1$ and
$w_3=w_2w_4b^6$ give
\begin{align*}
\gamma(t_i,w_0)&=\gamma(t_i,b^6)\,\gamma(t_{i+2},w_5)\,
  \gamma(t_{(i+2)\cdot w_5},w_1), & (i+2)\cdot w_5&=-i-1,\\
\gamma(t_i,w_3)&=\gamma(t_i,w_2)\,\gamma(t_{1-i},w_4)\,
  \gamma(t_{(1-i)\cdot w_4},b^6), & (1-i)\cdot w_4&=-i,
\end{align*}
which are \eqref{R0} and \eqref{R3}. The other four identities have two
factors each and are treated in the same way.
\end{proof}

\begin{proposition}\label{prop:upper}
For every even $n\ge2$, we have $S_K\subseteq\langle M\rangle^+$. Hence
$K\cap P_H=\langle M\rangle^+$.
\end{proposition}

\begin{proof}
Call a pair $(i,s)$, with $i\in\Z/(n-1)\Z$ and $0\le s\le5$,
\emph{available} if $\gamma(t_i,w_s)\in\langle M\rangle^+$. Since
$b^{6(n-1)}\in M$ and $\gamma(t_i,b^6)\in\{1,b^{6(n-1)}\}$,
Lemma~\ref{lem:lifted} shows that if the two pairs occurring on the
right-hand side of one of \eqref{R0}--\eqref{R5} are available, then so
is the pair on its left-hand side. We show that every pair is available.

Suppose first that $n=2$. Then $N=0$, there is a single position, and
$M=\{b^6,\gamma(t_0,w_2),\gamma(t_0,w_0),\gamma(t_0,w_4)\}$. Now
\eqref{R1}, \eqref{R3} and \eqref{R5} show that $(0,1)$, $(0,3)$ and
$(0,5)$ are available.

Suppose now that $n\ge4$, so that $N\ge1$. We represent positions by the
integers $i$ with $-N\le i\le N$; note that $N+1\equiv-N\pmod{n-1}$. By
\eqref{eq:M}, the following pairs are available from the start:
\begin{equation}\label{eq:seeds}
(0,2),\qquad (N,0),\qquad (-N,4),\qquad
(i,1)\ \ (-N\le i\le-1),\qquad (i,4)\ \ (1\le i\le N).
\end{equation}

\smallskip\noindent
\emph{Step 1: the pairs $(i,2)$ and $(i,3)$ for $-N\le i\le0$.}
The pair $(0,2)$ is in \eqref{eq:seeds}, and \eqref{R3} with $i=0$
gives $(0,3)$ from $(0,2)$ and $(1,4)$. For $i=-1,-2,\dots,-N$ in turn,
\eqref{R2} gives $(i,2)$ from $(i,1)$ and $(i+1,3)$, and then \eqref{R3}
gives $(i,3)$ from $(i,2)$ and $(1-i,4)$. Here $2\le1-i\le N+1$, so
$(1-i,4)$ is in \eqref{eq:seeds}.

\smallskip\noindent
\emph{Step 2: the pairs $(i,0)$ for $0\le i\le N$, and $(i,5)$ for
$1\le i\le N$ and for $i=-N$.}
The pair $(N,0)$ is in \eqref{eq:seeds}, and \eqref{R5} with $i=-N$
gives $(-N,5)$ from $(-N,4)$ and $(-N-1,0)=(N,0)$. For
$i=N-1,N-2,\dots,0$ in turn, \eqref{R0} gives $(i,0)$ from $(i+2,5)$ and
$(-i-1,1)$, and then \eqref{R5} gives $(i+1,5)$ from $(i+1,4)$ and
$(i,0)$. Here $(i+2,5)$ is the pair $(-N,5)$ when $i=N-1$, and was
obtained in the preceding round otherwise; the pairs $(-i-1,1)$ and
$(i+1,4)$ are in \eqref{eq:seeds}.

\smallskip\noindent
\emph{Step 3: all pairs $(i,1)$ and $(i,4)$.}
For $0\le i\le N$, \eqref{R1} gives $(i,1)$ from $(i,0)$, obtained in
Step~2, and $(-i,2)$, obtained in Step~1. For $-(N-1)\le i\le0$,
\eqref{R4} gives $(i,4)$ from $(i,3)$, obtained in Step~1, and
$(2-i,5)$, obtained in Step~2 because $2\le2-i\le N+1$. The remaining
pairs of these two types are in \eqref{eq:seeds}.

\smallskip\noindent
\emph{Step 4: the pairs $(i,0)$ for $-N\le i\le-1$, and $(i,5)$ for
$-(N-1)\le i\le0$.}
For $i=-1,-2,\dots,-N$ in turn, \eqref{R0} gives $(i,0)$ from $(i+2,5)$
and $(-i-1,1)$, and then \eqref{R5} gives $(i+1,5)$ from $(i+1,4)$ and
$(i,0)$. Here $(i+2,5)$ is the pair $(1,5)$ of Step~2 when $i=-1$, and
was obtained in the preceding round otherwise; the pairs $(-i-1,1)$ and
$(i+1,4)$ are available by Step~3.

\smallskip\noindent
\emph{Step 5: the pairs $(i,2)$ and $(i,3)$ for $1\le i\le N$.}
For $i=N,N-1,\dots,1$ in turn, \eqref{R2} gives $(i,2)$ from $(i,1)$ and
$(i+1,3)$, and then \eqref{R3} gives $(i,3)$ from $(i,2)$ and $(1-i,4)$.
Here $(i+1,3)$ is the pair $(-N,3)$ of Step~1 when $i=N$, and was
obtained in the preceding round otherwise; the pairs $(i,1)$ and
$(1-i,4)$ are available by Step~3.

\smallskip
Steps~1 and~5 give all pairs with $s\in\{2,3\}$, Steps~2 and~4 those
with $s\in\{0,5\}$, and Step~3 those with $s\in\{1,4\}$. Hence
$S_K\subseteq\langle M\rangle^+$. Since $M\subseteq S_K$, \eqref{eq:SK}
gives $K\cap P_H=\langle M\rangle^+$.
\end{proof}

\section{The lower bound}\label{sec:lower}

\begin{lemma}\label{lem:general}
Let $G$ be a group, let $\omega\colon G\to G^{\ab}\otimes\R$ be the
natural map, and let $S\subseteq G$ be a set with at least two elements
such that $P=\langle S\rangle^+$ is a positive cone of $G$. Then the
family $(\omega(s))_{s\in S}$ is linearly dependent. Consequently, if
$G^{\ab}\otimes\R$ has finite dimension $r\ge2$, then $|S|\ge r+1$.
\end{lemma}

\begin{proof}
Suppose that the family $(\omega(s))_{s\in S}$ is linearly independent,
and choose distinct elements $s_1,s_2\in S$. As $s_1s_2\inv\ne1$, either
$s_1s_2\inv\in P$ or $s_2s_1\inv\in P$. Every element of $P$ is a
non-empty product of elements of $S$, so its image under $\omega$ is a
combination of the vectors $\omega(s)$ with non-negative integer
coefficients. By independence, the coefficients of such a combination
are determined by the vector. But in $\omega(s_1)-\omega(s_2)$ the
coefficient of $\omega(s_2)$ is $-1$, and in $\omega(s_2)-\omega(s_1)$
the coefficient of $\omega(s_1)$ is $-1$, a contradiction.

For the second assertion, every non-trivial element of $G$ lies in $P$
or in $P\inv$, so $S$ generates $G$ as a group, and the vectors
$\omega(s)$ span $G^{\ab}\otimes\R$. If $|S|\le r$, these vectors form a
basis; then $|S|=r\ge2$ and the family is linearly independent, which
contradicts the first assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) is Proposition~\ref{prop:upper}. For part~(2), the
abelianisation of $F_n\times\Z$ is $\Z^{n+1}$, so
Lemma~\ref{lem:general} applies with $r=n+1\ge3$. Since
$K\cong F_n\times\Z$, part~(2) applies to the positive cone
$K\cap P_H=\langle M\rangle^+$ of $K$. Hence the $n+2$ elements listed in
\eqref{eq:M} are pairwise distinct, and the last assertion follows.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}\label{rmk:base}
For $n=2$ we have $K=H$, $T=\{1\}$ and $M=\{w_0,w_2,w_4,b^6\}$. By
\eqref{eq:coordinates},
\[
  \psi(M)=\{\,x,\ \ x\inv yxz\inv,\ \ x\inv y\inv z^2,\ \
   y\inv x\inv yxz\inv\,\}.
\]
These are four of the seven generators of the positive cone of
$F_2\times\Z$ displayed in \cite[proof of Corollary~1.3]{Su20}. By
Theorem~\ref{thm:main}, positive cones of $F_2\times\Z$ need at least
four generators.
\end{remark}

\begin{example}\label{ex:rank4}
Let $n=4$, so that $N=1$, $\kappa(0)=0$, $\kappa(1)=2$ and
$\kappa(-1)=1$; thus $t_0=1$, $t_1=b^{12}$ and $t_{-1}=b^6$. By
\eqref{eq:M-explicit},
\[
  M=\{\,b^{18},\ \ b^{-2}ab^{-8},\ \ b^{12}ab^{-4},\ \ b^{2}ab^{-12},\ \
   b^{5}ab^{3},\ \ b^{8}a\,\},
\]
the last five elements being $\gamma(t_0,w_2)$, $\gamma(t_1,w_0)$,
$\gamma(t_{-1},w_4)$, $\gamma(t_{-1},w_1)$ and $\gamma(t_1,w_4)$. To
write them in $F_4\times\Z$, recall that $V_4=\{v_0,v_1,v_2\}$,
$\sigma_y=(v_0\,v_1)$ and $\sigma_x=(v_1\,v_2)$. By
\cite[Remark~4.2]{Su26}, $\{1,y,yx\}$ is a Schreier transversal for $K_4$
in $F_2$, and the corresponding free basis of $K_4$ is
\[
  x_1=x,\qquad x_2=y^2,\qquad x_3=yx^2y\inv,\qquad x_4=yxyx\inv y\inv .
\]
In terms of this basis, $\psi$ maps the six generators as follows:
\[
\begin{aligned}
b^{18}&\mapsto x_2\inv x_3\inv x_4x_3x_1\inv x_4\inv x_2x_1\,z^{-3},&
b^{-2}ab^{-8}&\mapsto x_3\inv x_4\inv x_3x_2\,z,\\
b^{12}ab^{-4}&\mapsto x_2\inv x_3\inv x_4x_3x_1\inv x_4\inv x_3x_2\,z\inv,&
b^{2}ab^{-12}&\mapsto x_2\inv x_3\inv x_1x_3\inv x_4\inv x_3x_2\,z^{3},\\
b^{5}ab^{3}&\mapsto x_2\inv x_3\inv x_4x_3x_2x_1\,z^{-2},&
b^{8}a&\mapsto x_2\inv x_3\inv x_4x_3x_1\inv .
\end{aligned}
\]
\end{example}

\begin{remark}\label{rmk:size}
The assignment
\[
  a\mapsto\begin{pmatrix}0&-1\\1&1\end{pmatrix},\qquad
  b\mapsto\begin{pmatrix}1&0\\-1&1\end{pmatrix}
\]
respects the relation $ba^2b=a$, so it defines a homomorphism
$\Gamma_2\to\mathrm{SL}_2(\Z)$. It sends
\[
  b^pab^q\mapsto\begin{pmatrix}q&-1\\1-q-pq&p+1\end{pmatrix},\qquad
  b^k\mapsto\begin{pmatrix}1&0\\-k&1\end{pmatrix}.
\]
Hence $b^pab^q$ determines the pair $(p,q)$ and is not a power of $b$.
In \eqref{eq:sandwich} the exponent $6\kappa(i)-s$ determines $(i,s)$.
So the elements of $S_K$ listed in \eqref{eq:SK} are pairwise distinct,
and $S_K$ has $6(n-1)+1=6n-5$ elements.
\end{remark}

The cone $K\cap P_H$ has a further property, which is not needed for
Theorem~\ref{thm:main}. Let $\omega\colon K\to K^{\ab}$ be the
abelianisation map; recall that $K^{\ab}\cong\Z^{n+1}$.

\begin{proposition}\label{prop:lattice}
For every even $n\ge2$, we have $\omega(K\cap P_H)=K^{\ab}$. In
particular, no non-zero homomorphism $K\to\R$ is non-negative on
$K\cap P_H$.
\end{proposition}

\begin{proof}
For $q\in H$ put
\[
  \mathcal V(q):=\sum_{t\in T}\omega\bigl(\gamma(t,q)\bigr)\in K^{\ab}.
\]
By \eqref{eq:cocycle},
$\mathcal V(qq')=\sum_{t}\omega(\gamma(t,q))
+\sum_{t}\omega(\gamma(\overline{tq},q'))=\mathcal V(q)+\mathcal V(q')$,
because $t\mapsto\overline{tq}$ is a permutation of $T$. Thus
$\mathcal V\colon H\to K^{\ab}$ is a homomorphism to an abelian group,
the transfer, and it vanishes on commutators of $H$. By
Lemma~\ref{lem:coordinates},
\begin{equation}\label{eq:commutator}
  \psi(w_0w_2w_4b^6)=z\cdot y\inv x\inv yxz\inv=y\inv x\inv yx,
\end{equation}
so $w_0w_2w_4b^6$ is a commutator of $H$. Therefore
$\mathcal V(w_0)+\mathcal V(w_2)+\mathcal V(w_4)+\mathcal V(b^6)=0$,
which by \eqref{eq:delta} reads
\begin{equation}\label{eq:zero}
  \sum_{t\in T}\Bigl(\omega\bigl(\gamma(t,w_0)\bigr)
   +\omega\bigl(\gamma(t,w_2)\bigr)
   +\omega\bigl(\gamma(t,w_4)\bigr)\Bigr)+\omega\bigl(b^{6(n-1)}\bigr)=0 .
\end{equation}

Let $D$ be the family of the $3n-2$ elements $\gamma(t,w_0)$,
$\gamma(t,w_2)$, $\gamma(t,w_4)$, for $t\in T$, and $b^{6(n-1)}$. By
\eqref{R1}, \eqref{R3} and \eqref{R5}, every element of $S_K$ is a
non-empty product of members of $D$, so $K\cap P_H=\langle D\rangle^+$
by \eqref{eq:SK}. As every non-trivial element of $K$ lies in
$K\cap P_H$ or in its inverse, the family $D$ generates $K$ as a group.
Consequently the vectors $\omega(d)$, for $d$ in $D$, generate $K^{\ab}$
as a group, and by \eqref{eq:zero} the negative of each of them is the
sum of the others. Hence every element of $K^{\ab}$ is a combination of
these vectors with non-negative integer coefficients, not all zero; for
the zero element, use \eqref{eq:zero} itself. Such a combination is the
image under $\omega$ of a non-empty product of elements of $K\cap P_H$.
Therefore $\omega(K\cap P_H)=K^{\ab}$, and the last assertion follows
because a homomorphism $K\to\R$ factors through $\omega$.
\end{proof}

\begin{remark}
The occurrence of zero in $\omega(K\cap P_H)$ does not put the identity
in $K\cap P_H$. Every non-trivial element of the commutator subgroup of
$K$ lies in $K\cap P_H$ or in its inverse, so $K\cap P_H$ contains
non-trivial elements whose image in $K^{\ab}$ is zero. For $n=2$, the
element $w_0w_2w_4b^6$ of \eqref{eq:commutator} is one of them.
\end{remark}

\section*{Use of AI}
The mathematics and the text of this addendum were produced by large
language models, working from the author's prompts. Codex agents
(OpenAI; \texttt{gpt-6-astra} by the author's recollection, as the
project files do not record the model) found the generating set $M$ and
wrote the proofs of Proposition~\ref{prop:upper} and
Proposition~\ref{prop:lattice}. Claude Fable~5.2 (Anthropic), reviewing a
draft, proposed Lemma~\ref{lem:general}, which replaced a weaker lower
bound for the single cone $K\cap P_H$, and it wrote every section of the
text. The author posed the problem and directed the work.

The same models wrote a Lean~4 formalisation. With Mathlib and no
additional axioms, it proves that every finite set generating a positive
cone of $F_n\times\Z$ has at least $n+2$ elements, and that for every
even $n\ge2$ some positive cone of $F_n\times\Z$ is generated by exactly
$n+2$ elements. The Lean Comparator tool accepts both statements; it
re-checks the proofs with two independent kernels. The formalisation
has not yet been made public.

\end{document}